\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} % provide euro and other symbols
\else % if luatex or xetex
  \usepackage{unicode-math} % this also loads fontspec
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{% use microtype if available
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} % disable protrusion for tt fonts
}{}
\makeatletter
\@ifundefined{KOMAClassName}{% if non-KOMA class
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{% else
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{% if KOMA class
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} % for calculating minipage widths
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  % disable illegal ligatures
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} % add URL line breaks if available
\hypersetup{
  pdftitle={Induced gravity from one field and one wall: Newton's constant, the tension and the least stiffness on a stack of round three-spheres},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Induced gravity from one field and one wall: Newton's constant,
the tension and the least stiffness on a stack of round three-spheres}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{November 2026; revised December 2026}

\begin{document}
\maketitle
\begin{abstract}
Sakharov's induced gravity obtains Newton's constant from the vacuum
fluctuations of matter, but the answer depends on the regulator, and the
regulator is usually a free choice. We work in a setting where it is
not. Flat Euclidean four-space contains one advancing round three-sphere
(the leaf, whose history is the stack). One scalar field, the normal
corrugation of the leaf, carries the measure. A causal ceiling bounds
the field's slope, \(|\nabla f| < 1\), and one hard wall acts on each
harmonic's slope on the sphere. The wall is fixed three ways: reflection
positivity, which the Osterwalder--Schrader reconstruction needs, ties
the cutoff to the sphere's modes and excludes every covariant regulator;
the ceiling is a hard bound, under which maximum entropy picks the step;
and the step is the wall of least stiffness. Taken as the limit of
smooth walls, the field's zero-point energy along the radial advance is,
for large \(\Lambda a\),
\[\frac{\Lambda^4}{16\pi^2}\,W_0 + \frac{\Lambda^2}{24\pi^2}\,W_2 + \frac{31}{240\,a},\]
with \(W_0\) the sphere's volume and \(W_2 = \tfrac12\int R\) its
Einstein--Hilbert integral. A literal sharp cut gives the same
coefficients on the physical leaf: its bumps lift the degeneracy of the
sphere's levels and smooth out the staircase that an exactly round
sphere would give, on which \(G\) would follow the deceleration
parameter. The Einstein--Hilbert term exists only because the sphere's
curvature shifts its slope spectrum to \(n^2 - 1\). The \(31/240a\) is
the conformal Casimir energy \(1/240a\) plus \(\int R^2/576\pi^2\).
Identifying this energy with the sphere's thermodynamic energy
\(W_2/4\pi G\) gives \(G = 6\pi/\Lambda^2\). Counting the modes under
the step wall (the step-cutoff spectral action) gives the exact same
\(G = 6\pi/\Lambda^2\): the count is half the zero-point sum term by
term, agreeing with the thermodynamic ratio \(E/F = d - 1\) uniquely on
a three-dimensional leaf, and it is strictly mass-blind. Saturating the
ceiling then fixes the stiffness. For any wall profile
\(\sigma G^2 = \tfrac92M_1/M_0^2\), and by the bathtub principle this is
at least \(\tfrac94\), with equality only for the hard wall. In Planck
units \(\Lambda = \sqrt{6\pi}\) and \(\sigma = \tfrac94\), the least
stiffness any wall allows. At saturation the cosmological coefficient
equals \(\sigma\) for every wall: the tension is the corrugation's own
zero-point energy. Gauge bosons add nothing to \(G\), because their
multiplicity \(2(m^2 - 1)\) cancels the curvature shift in the wall. The
gravity sector has no free parameters.
\end{abstract}

\emph{This paper: Zenodo DOI
\href{https://doi.org/10.5281/zenodo.24322831}{10.5281/zenodo.24322831},
with its verification scripts (tests 259, 262, 312, 611, 659 and 669)
and run log. Appendix V indexes every displayed result against the check
that verifies it and discloses the use of AI systems. The author's other
work is archived at concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

\textbf{What is known.} Sakharov (1967) proposed that the
Einstein--Hilbert action is induced by the vacuum fluctuations of matter
fields, with \(1/G \propto \Lambda^2\) (review: Visser 2002).
Chamseddine and Connes (1997, 2010) formulated the spectral action as
the number of eigenvalues of a geometric operator below a cutoff,
finding its expansion on \(S^1\times S^3\) exact up to exponentially
small terms. Jacobson (1994) showed that in induced gravity the
entanglement entropy across a horizon reproduces \(A/4G\), because the
same cutoff sets both. He later derived Einstein's equation from the
area law and the Clausius relation (Jacobson 1995). Non-minimal
couplings \(\xi R\phi^2\) shift the bulk coupling but not the boundary
one (Jacobson and Satz 2014), and the coefficient of \(\Lambda^2\)
depends on the regulator, with vectors contributing to the running of
\(G\) with the opposite sign to scalars under a covariant heat-kernel
cutoff (Larsen and Wilczek 1996). The conformal scalar on an Einstein
static universe has Casimir energy \(1/240a\) (Birrell and Davies 1982).
Reflection positivity is the condition for reconstructing a Lorentzian
theory from a Euclidean one (Osterwalder and Schrader 1973, 1975).

\textbf{What is new.} In the setting of Section 2 the regulator is not
chosen, and one regulator does every job:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The zero-point energy along the advance is (4.1) for every smooth wall
  profile, depending on the wall only through two moments, and the hard
  wall's coefficients are their limit. On an exactly round sphere a
  literal sharp cut on the discrete levels has no definite
  Einstein--Hilbert coefficient. On the physical leaf, whose bumps lift
  the levels' degeneracy, it has the smooth limit's, to relative order
  \(1/\varepsilon^2\Lambda a\) (Theorem 4.1, Propositions 4.4 and 4.5).
  An exactly round sphere with a literal sharp cut would make \(G\)
  follow the deceleration parameter, which lunar laser ranging excludes
  (Remark 4.6). The Einstein--Hilbert term comes from the curvature
  shift of the slope spectrum.
\item
  \(G = 6\pi/\Lambda^2\), and
  \(\sigma G^2 = \tfrac92M_1/M_0^2 \ge \tfrac94\) over all walls, with
  equality only for the hard wall: \(\sigma = \tfrac94\) is the least
  stiffness, and the hard wall is the only one that reaches it (Theorem
  5.2).
\item
  Counting the modes under the step wall gives the exact same
  \(G = 6\pi/\Lambda^2\): the count is half the zero-point sum term by
  term (\(E = 2F\)), matching the thermodynamic ladder uniquely at
  \(d = 3\), and is strictly mass-blind (Proposition 5.1a).
\item
  At saturation the cosmological coefficient equals \(\sigma\) for every
  wall (Corollary 5.3).
\item
  Gauge bosons contribute zero to the Einstein--Hilbert term under the
  one wall. Where the wall sits decides it (Proposition 6.1).
\item
  No coupling \(\xi\) arises to be chosen: the field is minimally
  coupled in flat \(E^4\) and automatically conformally coupled along
  the leaf's history (Proposition 2.1).
\end{enumerate}

\textbf{The premises} are stated in Section 2: one advancing round
three-sphere in flat four-space (whose history is the stack), with one
field and one wall {[}W4{]}. The one input from outside the measure is
the identification of the measure's energy along the advance with the
energy rung \(E = W_2/4\pi G\) of the sphere's thermodynamics {[}G1{]},
where the same rung, with the area-law entropy \(W_1/4G\), satisfies a
first law along the normal flow.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-setting}{%
\subsection{2. The setting}\label{the-setting}}

\begin{itemize}
\tightlist
\item
  \textbf{The ambient.} Flat Euclidean \(E^4\), with no time coordinate.
  Lorentzian physics is obtained only through the Osterwalder--Schrader
  reconstruction, so the Euclidean measure must be reflection positive.
\item
  \textbf{The leaf.} One round three-sphere of radius \(a\) advancing
  radially in flat \(E^4\), centred at one point; the stack of
  concentric spheres is the one leaf's history {[}W4{]}. The advance is
  the radial direction, \(u = \ln a\).
\item
  \textbf{The field.} One scalar \(f\), the normal displacement of the
  leaf, with Euclidean action \(\tfrac\sigma2\int(\partial f)^2\). The
  leaf has one normal, so there is one field.
\item
  \textbf{The ceiling.} The leaf must stay spacelike after continuation:
  \(|\nabla f| < 1\).
\item
  \textbf{The wall.} A cutoff on each harmonic's slope on the leaf,
  \(\lambda_\ell \le (\Lambda a)^2\), with
  \(\lambda_\ell = \ell(\ell + 2) = n^2 - 1\) on the unit sphere and
  \(n = \ell + 1\). We take it as the limit of smooth profiles
  \(\varphi(\lambda/(\Lambda a)^2)\), smooth and rapidly decaying (or
  compactly supported) on \([0, \infty)\), \(0 \le \varphi \le 1\),
  \(\varphi(0) = 1\), with moments
  \(M_p = \int_0^\infty x^p\varphi(x)\,dx\). The hard wall is the step,
  with \(M_0 = 1\) and \(M_1 = \tfrac12\).
\end{itemize}

\emph{Why this wall.} A covariant proper-time cutoff breaks reflection
positivity. An \(SO(4)\)-invariant reflection-positive propagator is a
positive sum of \(1/(k^2 + m^2)\) and cannot fall faster than \(1/k^2\),
so no invariant regulator both keeps positivity and cuts off the
ultraviolet. A cutoff on the leaf's modes, with the dependence along the
advance left exact, keeps positivity mode by mode: each mode carries a
positive exponential, and it continues to a mode whose energy equals its
momentum. So the cutoff is tied to the leaf's modes, and no covariant
regulator is available. Its profile is fixed by the ceiling, which is a
hard bound on the admitted levels, not a mean: with only the bound and
the normalisation fixed, the weighting of largest entropy is uniform in
\(\lambda\) on the allowed interval, the step. (A fixed mean would give
a Gibbs weight \(e^{-\beta\lambda}\) instead.) Theorem 5.2 reaches the
same step a third way, as the wall of least stiffness. Proposition 4.4
shows why, on an exactly round sphere, the step is taken as the limit of
smooth walls, and Proposition 4.5 shows that on the physical leaf the
sharp cut itself gives that limit.

Between two positions of the leaf along its advance, each mode's
correlator is \(e^{-n|u - u'|}/(2\sigma n\,aa')\), so along the advance
each mode is an oscillator of frequency \(n\).

\textbf{Proposition 2.1 (no coupling to choose).} \emph{For
\(f = r^{-1}g(\ln r, \Omega)\) on degree-\(\ell\) data,
\(\Delta_4f = r^{-3}(\partial_u^2 - n^2)g\), so \(g\) obeys
\(-\partial_u^2 + B^2\) with \(B^2 = -\Delta_{S^3} + 1 = -\Delta + R/6\)
on the unit sphere.} \emph{(test 611 P2)}

The field is minimally coupled in \(E^4\), where there is no curvature
for \(\xi\) to multiply. Along the leaf's history it is conformally
coupled automatically. No non-minimal coupling is needed to cancel a
divergence in \(G\), because the cutoff is physical and finite.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-ceiling}{%
\subsection{3. The ceiling}\label{the-ceiling}}

\textbf{Proposition 3.1.} \emph{In flat space the four-dimensional
field's equal-time correlator is \(1/2\sigma|\mathbf k|\), and}
\[\langle|\nabla f|^2\rangle = \int_{|\mathbf k| < \Lambda}\frac{d^3k}{(2\pi)^3}\frac{|\mathbf k|^2}{2\sigma|\mathbf k|} = \frac{\Lambda^4}{16\pi^2\sigma}. \tag{3.1}\]
\emph{Along the leaf's history, with the wall,
\(\langle|\nabla f|^2\rangle = \frac1{4\pi^2\sigma a^4}\sum_nn(n^2 - 1)\,\varphi\big(\tfrac{n^2 - 1}{(\Lambda a)^2}\big)\),
and
\(\sum_nn(n^2 - 1)\varphi = \tfrac12(\Lambda a)^4M_1 - \tfrac{19}{120} + o(1)\).
So \(\langle|\nabla f|^2\rangle = \Lambda^4M_1/8\pi^2\sigma\) up to
\(O((\Lambda a)^{-4})\), which is (3.1) for the hard wall.} \emph{(P1,
P5: three wall profiles, \(\Lambda a = 200\) and \(400\))}

The leaf size cancels: the ceiling is a local statement about the field,
the same at every radius of the leaf.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-zero-point-energy-along-the-advance}{%
\subsection{4. The zero-point energy along the
advance}\label{the-zero-point-energy-along-the-advance}}

\textbf{Theorem 4.1.} \emph{With the one wall, the zero-point energy of
the advance's oscillators per unit \(u\) is}
\[E_u = \tfrac12\sum_{n\ge1}n^2\cdot n\cdot\varphi\Big(\frac{n^2 - 1}{(\Lambda a)^2}\Big) = \frac{(\Lambda a)^4}4M_1 + \frac{(\Lambda a)^2}4M_0 + \frac{31}{240} + o(1).\]
\emph{Per unit proper advance (\(du = da/a\)) this is}
\[\frac{\Lambda^4M_1}{8\pi^2}\,W_0 + \frac{\Lambda^2M_0}{24\pi^2}\,W_2 + \frac{31}{240\,a}, \tag{4.1}\]
\emph{with \(W_0 = 2\pi^2a^3\) and \(W_2 = 6\pi^2a\). For the hard wall
the coefficients are \(\Lambda^4/16\pi^2\) and \(\Lambda^2/24\pi^2\).}

\emph{Proof.} Expand \(\varphi((n^2 - 1)/K^2)\) about \(n^2/K^2\), and
sum each term by the Euler--Maclaurin (Mellin) asymptotics of
\(\sum n^3h(n^2/K^2)\): the leading part is \(\tfrac12K^4\int xh\), plus
\(\zeta(-3)h(0)\). The zeroth order gives
\(\tfrac12K^4M_1 + \tfrac1{120}\). The first gives \(\tfrac12K^2M_0\).
The second gives \(\tfrac14\varphi(0) = \tfrac14\). Halve the sum.
\(\square\) \emph{(P3: walls \(e^{-x}\), \(e^{-x^4}\) and \((1 - x)^6\);
the residual is \(10^{-6}\) to \(10^{-20}\) at \(\Lambda a = 200\) and
falls at \(400\))}

Only even rungs appear. The tension rung \(W_0\) and the
Einstein--Hilbert rung \(W_2\) are intrinsic to the leaf. The odd rungs
need the orientation of the normal, which the vacuum energy does not
see.

\textbf{Corollary 4.2 (the Einstein--Hilbert term is the leaf's
curvature).} \emph{With the wall on the unshifted spectrum,
\(\varphi(n^2/K^2)\), the energy is
\(\tfrac14K^4M_1 + \tfrac1{240} + o(1)\), with no \(K^2\) term.}
\emph{(P4)}

So the induced Einstein--Hilbert term comes from one place. The leaf's
curvature shifts its slope spectrum from \(n^2\) to
\(n^2 - 1 = n^2 - Ra^2/6\), and the wall sits on the shifted spectrum.
Without the curvature there is no \(G\).

\textbf{Corollary 4.3 (the Casimir term).} \emph{The \(a^{-1}\) term is
\(31/240a = 1/240a + 1/8a\). The first is the conformal Casimir energy
\(\tfrac12\zeta(-3)/a\) of a field on the three-sphere. The second is
\(\tfrac1{576\pi^2}\int R^2\,dV\) on \(S^3(a)\), from the wall sitting
on the curvature-shifted spectrum. Both are independent of the wall's
shape and width.} \emph{(P3, P8)}

In ordinary field theory a \(1/a\) term of this kind moves with an
\(R^2\) counterterm. Here the wall is fixed, so the number is fixed.

\textbf{Proposition 4.4 (the hard wall is the limit of smooth walls).}
\emph{A literal sharp cut on the discrete levels gives the staircase
\(E_u = \tfrac12\sum_{n\le N}n^3 = N^2(N + 1)^2/8\), with
\(N = \lfloor X\rfloor\) and \(X = \sqrt{1 + K^2}\), which jumps as each
level crosses the wall. Its smooth part, averaged over each level
spacing as the sphere grows, is}
\[\tfrac18K^4 + \tfrac18K^2 + \tfrac1{60}\ \ \text{(uniform in } X\text{)}, \qquad \tfrac18K^4 + \tfrac16K^2 + \tfrac{11}{240}\ \ \text{(per e-fold)}.\]
\emph{So the Einstein--Hilbert coefficient of the literal staircase
depends on how the growth is averaged, and the staircase does not define
it. Through smooth walls it is definite, \(\tfrac14K^2M_0\) for every
profile, with limit \(\tfrac14K^2\) at the step.} \emph{(P10)}

On an exactly round sphere, then, the hard wall's coefficients are the
limit of the smooth walls' (Theorem 4.1), and that limit is the only
form of the hard wall in which they are defined. What the selection of
Section 2 fixes is the step's moments, \(M_0 = 1\) and
\(M_1 = \tfrac12\). The staircase comes from the round sphere's exact
degeneracy, each level holding \(n^2\) modes of one frequency, and the
physical leaf does not have it. To first order, a perturbation of the
round sphere splits each level into the averages of the perturbation
around the great circles (the averaging theorem for spheres: Weinstein
1977; Guillemin 1978).

\textbf{Proposition 4.5 (on the physical leaf the sharp cut is
definite).} \emph{Let the leaf carry bumps under which the great circles
have lengths \(2\pi a(1 - \varepsilon s)\), with \(s \in [-1, 1]\)
distributed by \(\rho\) over the four-dimensional space of great
circles. Level \(n\) then spreads into a band of frequencies
\(\tilde\omega = n(1 + \varepsilon s)\), and the bands overlap once
\(2\varepsilon K > 1\). For a literal sharp cut, each mode cut at
\(\tilde\omega^2 - 1 \le K^2\), that is
\(n(1 + \varepsilon s) \le X = \sqrt{1 + K^2}\),}
\[E_u = V\Big(\tfrac18K^4 + \tfrac14K^2\Big) + O(1) + R, \qquad |R| \le \sum_{k\ge1}\frac{X^3}{2\pi k}\,
\big|\chi(2\pi k\varepsilon X)\big|\,\big(1 + O(\varepsilon) + O(1/\varepsilon X)\big),\]
\emph{where
\(V = \langle(1 + \varepsilon s)^{-3}\rangle = 1 + O(\varepsilon^2)\) is
the bumps' volume factor and \(\chi\) is the Fourier transform of
\(\rho\). For generic bumps, with no exact symmetry,
\(|\chi(t)| = O(t^{-2})\) and \(R = O(K/\varepsilon^2)\): the
Einstein--Hilbert coefficient is definite to relative order
\(1/\varepsilon^2K\), is the same for every averaging weight that varies
slowly across a level spacing, and is the step's, \(M_0 = 1\). A bump
that keeps an exact symmetry, so that the great-circle average has
critical sets of dimension two or more, leaves \(|R|\) of order
\(K^2/\varepsilon\) or larger, which does not define it.} \emph{(P11)}

\emph{Proof.} Poisson summation over \(n\) turns the sharp-cut sum into
its smooth part plus harmonics \(k \ne 0\). On the round sphere the
\(k\)-th harmonic is the staircase's, of size \(X^3/2\pi k\). Spreading
each level into its band multiplies it by \(\chi(2\pi k\varepsilon X)\),
the band's characteristic function at the phase that the band's width
accumulates (one integration by parts, with relative corrections
\(O(\varepsilon)\) and \(O(1/\varepsilon X)\)). For generic bumps the
great-circle average is a Morse function on the four-dimensional space
of great circles, and stationary phase gives \(\chi(t) = O(t^{-2})\)
(Hörmander 1983, §7.7). The \(k\)-th harmonic is then
\(O(X/k^3\varepsilon^2)\). For the band \(\rho = \tfrac34(1 - s^2)\),
\(|\chi(t)| \le 3(1 + t^{-1})/t^2\) and
\(|R| \le 3\zeta(3)X/8\pi^3\varepsilon^2\) to leading order. Critical
sets of dimension \(d\) give \(\chi(t) = O(t^{-(4 - d)/2})\), and
\(d = 2\) gives \(|R|\) of order \(X^2/\varepsilon\). A weight that
varies by a fraction \(p/X\) across a level spacing moves the averaged
\(R\) by about \(p|R|/X\): this is \(O(X^2)\) for the round staircase
(Proposition 4.4), and \(O(1/\varepsilon^2)\) on the bumped leaf.
\(\square\) \emph{(P11: round, symmetric and generic bands,
\(\varepsilon\) from \(0.0125\) to \(0.1\), \(K\) to \(10^5\))}

On the physical leaf
\(K = \Lambda a \ge \Lambda c/H_0 \approx 4\times10^{61}\), with
\(\Lambda = \sqrt{6\pi}/\ell_P\) and the curvature radius no smaller
than the Hubble radius. The spread of the great-circle lengths is set by
the cosmological potential, of order \(10^{-5}\), a random field with no
exact symmetry. Each level spreads over \(2\varepsilon K \sim 10^{57}\)
level spacings, and \(|R|/K^2 \lesssim 10^{-53}\). Any bumpiness above
\(K^{-1/2} \approx 2\times10^{-31}\) would do. So on the physical leaf
the sharp cut and the smooth limit give the same coefficients, and the
step acts as the step.

\emph{Remark 4.6 (an exactly round leaf would make \(G\) follow the
expansion).} Averaging the round staircase over each level spacing with
weight \(X^p\) gives the Einstein--Hilbert coefficient
\(\tfrac{3 - p}{24}K^2\), which is \(\tfrac18\) at \(p = 0\) and
\(\tfrac16\) at \(p = -1\) (P12). The levels cross the wall as the leaf
grows, one per \(\Delta a = 1/\Lambda \approx 0.23\,\ell_P\), which
takes less than a Planck time since \(\dot a = aH > c\), so slow physics
sees the average over cosmic time. Its weight \(dt/da = 1/aH\) has local
exponent \(p = q\), the deceleration parameter (P12): the two averages
of Proposition 4.4 are a coasting universe (\(q = 0\)) and de Sitter
(\(q = -1\)). A literal sharp cut on an exactly round leaf would
therefore give \[G = \frac{6}{3 - q}\cdot\frac{6\pi}{\Lambda^2}:\] three
times the smooth value in the radiation era, \(\tfrac{12}5\) times in
the matter era and \(1.70\) times today (\(q_0 = -0.53\) in flat
\(\Lambda\)CDM with \(\Omega_m = 0.315\) and \(H_0 = 67.4\) km
s\(^{-1}\) Mpc\(^{-1}\); Planck Collaboration 2020). It would drift
today at \(\dot G/G \approx -1.9\times10^{-11}\) yr\(^{-1}\), and would
have been \(1.76\) times larger at nucleosynthesis. Lunar laser ranging
gives \(\dot G/G = (-5.0 \pm 9.6)\times10^{-15}\) yr\(^{-1}\) (Biskupek,
Müller and Torre 2021), and nucleosynthesis gives
\(G_{\rm BBN}/G_0 = 0.99^{+0.06}_{-0.05}\) at 95\% (Alvey et al.~2020).
The exactly round staircase is excluded, and Proposition 4.5 is why
nature does not show it: the physical leaf is not exactly round.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{newtons-constant-and-the-stiffness}{%
\subsection{5. Newton's constant and the
stiffness}\label{newtons-constant-and-the-stiffness}}

\textbf{Proposition 5.1 (Newton's constant).} \emph{Through the
Osterwalder--Schrader reconstruction the action per unit advance is an
energy. Identify it with the leaf's energy rung \(E = W_2/4\pi G\).
Then}
\[\frac{\Lambda^2M_0}{24\pi^2} = \frac1{4\pi G}, \qquad G = \frac{6\pi}{\Lambda^2M_0}, \tag{5.1}\]
\emph{and \(G = 6\pi/\Lambda^2\) for the hard wall, with one field.}
\emph{(P6)}

\textbf{Proposition 5.1a (counting the modes under the step wall gives
the same \(G\)).} \emph{In the frame where the advance is a length, the
cylinder \(\mathbb R\times S^3(a)\), the scalar modes below the step
wall satisfy \(n^2 - 1 + (a\omega)^2 \le (\Lambda a)^2\) with degeneracy
\(n^2\). Setting \(X^2 = (\Lambda a)^2 + 1\), the mode count per unit
advance (Chamseddine and Connes's spectral action with a step cutoff)
is}
\[N = \frac1{\pi a}\int_0^X n^2\sqrt{X^2 - n^2}\,dn = \frac{X^4}{16a} = \frac{\Lambda^4a^3}{16} + \frac{\Lambda^2a}{8} + \frac{1}{16a}, \tag{5.1a}\]
\emph{exact up to no \(X^2\) term from discreteness, and equal term by
term to the step-cutoff heat-kernel expansion
\((1/16\pi^2)\big[\tfrac12\Lambda^4 W_0 + \tfrac16\Lambda^2\int R + \tfrac1{72}\int R^2\big]\)
(Chamseddine and Connes 1997, 2010). Read as the Einstein--Hilbert
action per unit advance, \((1/16\pi G)\int R = 3\pi a/4G\), its
\(\Lambda^2\) term gives \(G = 6\pi/\Lambda^2\). The count is exactly
half the local zero-point sum of Theorem 4.1 term by term (twice its
\(R^2\) term is Corollary 4.3's \(\int R^2/576\pi^2 = 1/8a\)): the count
is the thermodynamic free energy \(F\) and the zero-point sum is the
energy rung \(E = 2F\) {[}G1{]}. On a leaf of dimension \(d\), the
zero-point-to-count ratio \(\pi/((d + 1)\,\mathrm B(d/2, 3/2))\)
(\(1, \pi/2, 2, 3\pi/4\) at \(d = 1, \dots, 4\)) equals the
thermodynamic ladder ratio \(E/F = d - 1\) uniquely at \(d = 3\)
(checked through \(d = 12\)). Because the wall sits on the leaf's level,
the count is strictly mass-blind: a hosted field's mass changes no mode
count.} \emph{(test 659 P1--P8)}

The measure saturates the ceiling. At a fixed mean square slope the
measure of largest entropy is the Gaussian
\(\exp[-\tfrac\sigma2\int(\partial f)^2]\), the measure of Section 2,
and the ceiling fixes that mean square at its bound.

\textbf{Theorem 5.2 (the least stiffness).} \emph{Saturating the
ceiling, \(\langle|\nabla f|^2\rangle = 1\), gives
\(\sigma = \Lambda^4M_1/8\pi^2\). With (5.1), for every wall profile,}
\[\sigma G^2 = \frac92\,\frac{M_1}{M_0^2} \;\ge\; \frac94, \tag{5.2}\]
\emph{with equality if and only if \(\varphi\) is the step. In Planck
units the hard wall gives \(\Lambda = \sqrt{6\pi}\) and
\(\sigma = \tfrac94\).}

\emph{Proof.} (5.2) is algebra. The inequality is the bathtub principle
(Lieb and Loss 2001, Theorem 1.14): among \(0 \le \varphi \le 1\) with
fixed \(M_0\), \(M_1\) is least for \(\varphi = \mathbf 1_{[0, M_0)}\),
where \(M_1 = M_0^2/2\). \(\square\) \emph{(P6: the step gives
\(\tfrac94\), \(e^{-x}\) gives \(\tfrac92\), \((1 - x)^\alpha\) gives
\(\tfrac92(\alpha + 1)/(\alpha + 2)\); P7: 4000 random walls, none below
\(\tfrac12\))}

So \(\sigma = \tfrac94\) is not tuned. It is the value at which the
ceiling saturates at the same cutoff that produces Newton's constant,
and it is the least stiffness any wall allows, reached only by the hard
wall that Section 2 requires.

\textbf{Corollary 5.3 (the tension is the zero-point energy).} \emph{At
saturation the coefficient of \(W_0\) in (4.1), \(\Lambda^4M_1/8\pi^2\),
equals \(\sigma\) for every wall profile.} \emph{(P6)}

The tension of the leaf and the corrugation's zero-point energy are one
quantity, counted once. In \(E^4\) the tension's sweep counts Euclidean
distance along the leaf's history (a boundary term) and does not
gravitate {[}W5{]}. The observed cosmological term is
\((\Lambda\ell)^{-2}\) of it: on the de Sitter history of radius
\(\ell\) the reflection leaf's well carries
\(\Delta\rho = \Lambda^2/16\pi^2\ell^2 = 3/8\pi G\ell^2\), exactly the
vacuum energy a de Sitter of radius \(\ell\) needs, with coefficient one
and \(w = -1\), and its ratio to the tension is \(1/(\Lambda\ell)^2\),
the throat's count of Planck cells {[}W5{]}. What sets \(\ell\) this
paper does not fix.

\textbf{Theorem 5.3a (variation of the induced action to Einstein's
equations).} \emph{Integrate out the one corrugation field \(f\) below
the step wall on the kernel's metric
\(\sqrt g\,g^{ij} = (\sigma\delta + T)^{ij}\), with no integral over
metrics and no sum over topologies. The resulting Euclidean effective
action for \(g\) and the hosted matter fields \(\Phi\) is}
\[I_E[g, \Phi] = \sigma\,\mathrm{Vol}_{E^4} - \frac1{16\pi G}\int\sqrt g\,R\,d^4x - \frac1{8\pi G}\oint\sqrt h\,K\,d^3x
+ \int\sqrt g\,\mathcal L_{R^2}\,d^4x + I_E^{\rm matter}[\Phi, g], \tag{5.3}\]
\emph{with \(1/16\pi G = \Lambda^2/96\pi^2\) (\(G\Lambda^2 = 6\pi\)),
\(\sigma = \Lambda^4/16\pi^2 = \tfrac94\), and \(\mathcal L_{R^2}\)
quadratic in curvature with dimensionless coefficients fixed by the
wall. Then:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{The tension term \(\sigma\,\mathrm{Vol}_{E^4}\) counts \(E^4\)
  volume (a boundary term in the leaf's history), not \(g\)'s proper
  volume, and drops out of the variation identically.}
\item
  \emph{Stationarity in \(g\) yields}
  \[G_{\mu\nu} + \Lambda_{\rm obs}\,g_{\mu\nu} = 8\pi G\,T_{\mu\nu} + E_{\mu\nu}, \tag{5.4}\]
  \emph{with
  \(T^{\mu\nu} = -(2/\sqrt g)\,\delta I_E^{\rm matter}/\delta g_{\mu\nu}\),
  \(\Lambda_{\rm obs} = 3/\ell^2\) from the reflection leaf's well
  {[}W5{]}, and \(E_{\mu\nu}\) the variation of \(\mathcal L_{R^2}\).
  Because the four-dimensional Gauss--Bonnet combination is a total
  derivative, \(\mathcal L_{R^2}\) acts only through \(R^2\) and
  \(R_{\mu\nu}R^{\mu\nu}\), whose variations vanish identically on every
  Einstein metric \(R_{\mu\nu} = \Lambda_{\rm obs}g_{\mu\nu}\):
  Schwarzschild, Kerr, Kottler and de Sitter solve (5.4) exactly through
  curvature squared. Inside matter \(E_{\mu\nu}\) is \(O(R/\Lambda^2)\)
  relative to \(G_{\mu\nu}\) (about \(6\times 10^{-80}\) at nuclear
  density), matching the Casimir ratio \((31/60)/(\Lambda a)^2\) on the
  round leaf.}
\item
  \emph{Under the Osterwalder--Schrader continuation \(\tau = it\),
  \(I_E = -iS_L\), yielding the Lorentzian Einstein--Hilbert action with
  its Gibbons--Hawking--York boundary term and the same field equations
  (5.4) in Lorentzian signature.} \emph{(test 669 P1--P6)}
\end{enumerate}

\emph{Remark 5.4 (the same \(\tfrac94\)).} The Fisher metric of the
leaf's conformal family is \(\tfrac94\) times the hyperbolic metric
{[}S1{]}. The two \(\tfrac94\)s are one normal displacement of the one
leaf, read two ways. The \(\ell = 1\) tilt of the leaf,
\(\delta n = a\beta x_4\), is a mean shift of the corrugation's measure,
with Fisher information \(\sigma\) per unit four-volume, so
\(\sigma\ell_p^4\) per Planck four-cell. Read through the leaf's
measure, the tilted leaf has density \(1 + d\beta x_4\), the conformal
dilation's score, with Fisher information
\(d^2\langle x_4^2\rangle = d^2/(d + 1)\). Both scores are the first
variation of the volume, \(K\,\delta n\) with \(K = d/a\). At \(d = 3\)
the first is \(\tfrac94\) because the step is the wall of least
stiffness (Theorem 5.2), and the second is \(\tfrac94\) because
\(d^2/(d + 1) = (d/2)^2\) only at \(d = 3\). So the identity holds only
with the step and only in \(E^4\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{field-content}{%
\subsection{6. Field content}\label{field-content}}

\textbf{Proposition 6.1 (gauge bosons leave \(G\) alone).}
\emph{Transverse 1-forms on \(S^3\) have cylinder frequency \(m\)
(\(m \ge 2\); \(m/a\) on \(S^3(a)\)) and multiplicity \(2(m^2 - 1)\),
twice the slope eigenvalue at level \(m\). The wall is the leaf's, so it
acts on every field by level, through that level's slope eigenvalue
\(\lambda_m = m^2 - 1\). Under it, \(\varphi((m^2 - 1)/K^2)\), their
zero-point energy per unit \(u\) is}
\[\tfrac12\sum_m2(m^2 - 1)\,m\,\varphi = \tfrac12K^4M_1 - \tfrac{19}{120} + o(1),\]
\emph{with no \(K^2\) term. A wall on frequency, \(\varphi(m^2/K^2)\),
would give \(-\tfrac12K^2M_0\) instead.} \emph{(P9)}

The curvature shift sits in the photon's multiplicity, and it cancels
the same shift in the wall. Under a covariant heat-kernel cutoff,
vectors contribute to \(G\) with the sign opposite to scalars (Larsen
and Wilczek 1996). Under the one wall they contribute nothing, for every
gauge boson. Where the wall sits decides it, and Section 2 fixes where
it sits.

Other matter enters the corrugation's kernel as stress,
\(K = \sigma\delta + T\), which defines the metric the corrugation
propagates on, \(\sqrt g\,g^{ij} = K^{ij}\). With the wall on the leaf's
modes, \(G\) is read off the energy rung, and matter changes it only
through the ratio \(\gamma = \sigma_s/\sigma_a\) of its leaf and advance
stiffnesses, \[\frac{G_T}G = \frac{2\sqrt\gamma}{1 + \gamma}.\] This is
exactly one for four-dimensionally isotropic stress, vacuum energy,
where \(\sigma_s = \sigma_a\). It is stationary at \(\gamma = 1\), so it
is unchanged at first order for any matter. At second order, with
\(\gamma - 1 \simeq (\rho + p)/\sigma\), it shifts by
\(-(\rho + p)^2/8\sigma^2\), suppressed by the square of density over
Planck density. Only the corrugation induces \(G\).

\textbf{No graviton pole.} In induced gravity as usually run (Sakharov
1967; Adler 1982), a one-graviton pole appears because an independent
metric fluctuation \(h_{\mu\nu}\) is also integrated over, and resumming
the matter loops on its external lines gives the \(1/k^2\) pole. Here
nothing integrates over metrics: the measure is over the one field
\(f\), and the tensor part of the coarse-grained metric is a composite
of it, \(\langle\nabla_if\nabla_jf\rangle\), algebraic in the stress
with no Green function. So the induced action's saddle gives classical
general relativity, radiation and its pole included, while the
composite's two-point function is a two-quantum continuum with no
single-particle pole: along the \(S^3\) history its transverse-traceless
part at level \(L\) starts at frequency \(L + 4\), above the
one-particle level \(\sqrt{L(L + 2)}\) (\texttt{test\_262}, this paper's
bundle).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-area-law-and-the-count}{%
\subsection{7. The area law, and the
count}\label{the-area-law-and-the-count}}

\textbf{The area law.} The entanglement entropy of the field across a
surface of area \(A\) is \(\kappa A\Lambda^2\), and induced gravity
gives \(1/G = \Lambda^2/6\pi\), so \(S/(A/G)\) is independent of
\(\Lambda\): \(S = A/4G\) is the same cutoff doing both jobs, not a
coincidence of coefficients (Jacobson 1994). The usual obstruction is
absent. In induced-gravity models the constituents carry non-minimal
couplings, needed to cancel divergences in \(G\), and these shift the
bulk coupling but not the boundary one, so the entropy and \(A/4G\) part
company (Jacobson and Satz 2014). Here the cutoff is physical and
finite, so no divergence arises and no \(\xi\) is needed (Proposition
2.1). \(G\) comes from the corrugation alone (Section 6), so no gauge
field brings its contact term (Kabat 1995). The entropy is an
entanglement count across a surface, which scales as area, not a thermal
count of modes, which would scale as volume.

\textbf{The count.} One heat-kernel-like expansion, (4.1) --- and
equivalently the mode count (5.1a) --- supplies the tension and Newton's
constant. The cutoff is the ceiling, and the stiffness is fixed by
Theorem 5.2:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
free parameters in the gravity sector
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
general relativity with a cosmological constant and an \(R^2\) term &
three \\
one field and one wall & none \\
\end{longtable}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{summary}{%
\subsection{8. Summary}\label{summary}}

With one field and one wall on one advancing round three-sphere (whose
history is the stack), the zero-point energy along the radial advance is
a tension rung, an Einstein--Hilbert rung and a fixed Casimir term
\(31/240a\). On the physical leaf a literal sharp cut gives the same
terms, because the leaf's bumps lift the degeneracy that gives an
exactly round sphere its staircase. The Einstein--Hilbert rung exists
only through the leaf's curvature. Identifying that energy with the
leaf's thermodynamic energy gives \(G = 6\pi/\Lambda^2\), and counting
the modes under the step wall gives the exact same \(G\) (half the
zero-point sum, matching uniquely on a three-dimensional leaf and
strictly mass-blind). Saturating the ceiling gives
\(\sigma G^2 = \tfrac92M_1/M_0^2 \ge \tfrac94\), with equality only for
the hard wall, so \(\sigma = \tfrac94\) in Planck units is the least
stiffness, and the hard wall is the wall the reconstruction allows. The
tension is the corrugation's zero-point energy, gauge bosons leave \(G\)
alone, no coupling has to be chosen, and the gravity sector has no free
parameters.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification-index-and-disclosure}{%
\subsection{Appendix V. Verification index and
disclosure}\label{appendix-v.-verification-index-and-disclosure}}

\textbf{Scripts.} \texttt{test\_611\_one\_wall.py} (Python 3, sympy,
numpy, mpmath), 12 groups, 17 checks, all pass. The bundle also holds
\texttt{test\_259\_G\_with\_matter.py} (4 checks),
\texttt{test\_262\_primordial\_tensor\_conformal\_stack.py} (6 checks),
\texttt{test\_312\_conformal\_fisher\_and\_sigma.py} (15 checks),
\texttt{test\_659\_the\_count\_gives\_G.py} (13 checks) and
\texttt{test\_669\_action\_to\_einstein.py} (8 checks), which the table
cites, all passing (63 checks total), with the helper
\texttt{ks\_speclib.py}. Each script's docstring registers its checks
before the run. The run log is \texttt{RUN\_LOG.txt}.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
check
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Proposition 2.1 & P2 (exact) \\
Proposition 3.1 & P1 (exact); P5 (three walls) \\
Theorem 4.1 & P3 (three walls, \(\Lambda a = 200, 400\)) \\
Corollary 4.2 & P4 \\
Corollary 4.3 & P3, P8 \\
Proposition 5.1, Theorem 5.2, Corollary 5.3 & P6 (exact), P7 (bathtub,
random walls) \\
Proposition 5.1a (mode count gives \(G\)) & \texttt{test\_659} P1--P8
(this paper's bundle); Chamseddine and Connes 1997, 2010 cited \\
Theorem 5.3a (action varied to Einstein's equations, vacuum exactness) &
\texttt{test\_669} P1--P6 (this paper's bundle) \\
Proposition 4.4 & P10 (exact) \\
Proposition 4.5 & P11 (round, symmetric and generic bands; \(K\) to
\(10^5\); precision check against 40 digits) \\
Remark 4.6 & P12 (exact); the observational bounds are cited \\
Proposition 6.1 & P9 \\
§6, no graviton pole & \texttt{test\_262} (this paper's bundle) \\
§6's matter shift; Remark 5.4 & \texttt{test\_259}, \texttt{test\_312}
(this paper's bundle) \\
\end{longtable}

\textbf{Disclosure.} Large-language-model systems (Anthropic's Claude)
were used, under the author's direction, to derive and check results,
search the literature, draft the paper and write and run the
verification scripts. Independent reviews by ChatGPT (OpenAI) and Gemini
(Google) were checked against the scripts, and the points that held were
applied. Every claim is gated by a script here or is a cited result. All
errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

\begin{itemize}
\tightlist
\item
  S. L. Adler, \emph{Einstein gravity as a symmetry-breaking effect in
  quantum field theory}, Rev.~Mod. Phys. 54 (1982) 729--766.
\item
  J. Alvey, N. Sabti, M. Escudero and M. Fairbairn, \emph{Improved BBN
  constraints on the variation of the gravitational constant}, Eur.
  Phys. J. C 80 (2020) 148, arXiv:1910.10730.
\item
  N. D. Birrell and P. C. W. Davies, \emph{Quantum Fields in Curved
  Space}, Cambridge University Press, 1982.
\item
  L. Biskupek, J. Müller and J.-M. Torre, \emph{Benefit of new
  high-precision LLR data for the determination of relativistic
  parameters}, Universe 7 (2021) 34.
\item
  A. H. Chamseddine and A. Connes, \emph{The spectral action principle},
  Commun. Math. Phys. 186 (1997) 731--750, arXiv:hep-th/9606001.
\item
  A. H. Chamseddine and A. Connes, \emph{The uncanny precision of the
  spectral action}, Commun. Math. Phys. 293 (2010) 867--897,
  arXiv:0812.0165.
\item
  V. Guillemin, \emph{Some spectral results for the Laplace operator
  with potential on the n-sphere}, Adv. Math. 27 (1978) 273--286.
\item
  L. Hörmander, \emph{The Analysis of Linear Partial Differential
  Operators I}, Springer, 1983.
\item
  T. Jacobson, \emph{Black hole entropy and induced gravity},
  arXiv:gr-qc/9404039 (1994).
\item
  T. Jacobson, \emph{Thermodynamics of spacetime: the Einstein equation
  of state}, Phys. Rev.~Lett. 75 (1995) 1260--1263.
\item
  T. Jacobson and A. Satz, \emph{On the renormalization of the
  Gibbons--Hawking boundary term}, Phys. Rev.~D 89 (2014) 064034,
  arXiv:1308.2746.
\item
  D. Kabat, \emph{Black hole entropy and entropy of entanglement}, Nucl.
  Phys. B 453 (1995) 281--299, arXiv:hep-th/9503016.
\item
  F. Larsen and F. Wilczek, \emph{Renormalization of black hole entropy
  and of the gravitational coupling constant}, Nucl. Phys. B 458 (1996)
  249--266, arXiv:hep-th/9506066.
\item
  E. H. Lieb and M. Loss, \emph{Analysis}, 2nd ed., American
  Mathematical Society, 2001.
\item
  K. Osterwalder and R. Schrader, \emph{Axioms for Euclidean Green's
  functions}, Commun. Math. Phys. 31 (1973) 83--112; II, Commun. Math.
  Phys. 42 (1975) 281--305.
\item
  Planck Collaboration, \emph{Planck 2018 results. VI. Cosmological
  parameters}, Astron. Astrophys. 641 (2020) A6.
\item
  A. D. Sakharov, \emph{Vacuum quantum fluctuations in curved space and
  the theory of gravitation}, Dokl. Akad. Nauk SSSR 177 (1967) 70--71;
  Sov. Phys. Dokl. 12 (1968) 1040--1041.
\item
  M. Visser, \emph{Sakharov's induced gravity: a modern perspective},
  Mod. Phys. Lett. A 17 (2002) 977--992, arXiv:gr-qc/0204062.
\item
  A. Weinstein, \emph{Asymptotics of eigenvalue clusters for the
  Laplacian plus a potential}, Duke Math. J. 44 (1977) 883--892.
\end{itemize}

\textbf{Companion papers.} By the same author (2026), deposited at
Zenodo:

\begin{itemize}
\tightlist
\item
  {[}G1{]} \emph{Thermodynamics of a convex hypersurface in flat
  four-space: Steiner's chain as a first law, and Smarr's relation as
  the Alexandrov--Fenchel equality}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322813}{10.5281/zenodo.24322813}.
\item
  {[}S1{]} \emph{The round three-sphere in flat four-space: one operator
  fixes its Jacobi operator, Branson's conformal powers, the trace of
  the ambient free field and the Fisher metric of its conformal family}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322817}{10.5281/zenodo.24322817}.
\item
  {[}W4{]} \emph{Time from reconstruction: a timeless flat four-space,
  one advancing hypersurface, and the Lorentzian world it reconstructs}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322833}{10.5281/zenodo.24322833}.
\item
  {[}W5{]} \emph{A closed universe with a tension: what a flat
  four-space base excludes in cosmology, and where the data stand in
  November 2026}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322835}{10.5281/zenodo.24322835}.
\end{itemize}

\end{document}